\documentclass[11pt]{article}
\usepackage[paperwidth=7.75in,paperheight=10.55in,left=.64in,right=.64in,top=.80in,bottom=.80in,headheight=17pt,headsep=14pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,xcolor,booktabs,fancyhdr,hyperref}
\newcommand{\titles}{\rmfamily}
\definecolor{ink}{HTML}{132A41}
\definecolor{deep}{HTML}{00665E}
\definecolor{mint}{HTML}{E6F4F0}
\definecolor{muted}{HTML}{455F70}
\definecolor{rulec}{HTML}{8AA2AA}
\definecolor{rust}{HTML}{863C1F}
\definecolor{sand}{HTML}{FCF1E9}
\hypersetup{colorlinks=true,urlcolor=deep,linkcolor=deep,pdftitle={Counting failed first drops in Collatz orbits},pdfauthor={Liam Perin},pdfsubject={Shortcut Collatz map and coefficient stopping time}}
\newcommand{\running}{}
\newcommand{\pagepart}[2]{\clearpage\renewcommand{\running}{#1}\pdfbookmark[1]{#2}{sec\thepage}{\titles\bfseries\fontsize{20.3}{23}\selectfont #2\par}\vspace{1pt}}
\newcommand{\sub}[1]{\par\vspace{3pt}{\color{deep}\bfseries\fontsize{13.2}{15}\selectfont #1\par}\nopagebreak}
\newcommand{\callout}[3]{\par\vspace{2pt}{\setlength{\fboxsep}{8pt}\colorbox{#1}{\parbox{\dimexpr\linewidth-16pt\relax}{\color{#2}#3}}}\par\vspace{1pt}}
\newcommand{\note}[1]{\callout{mint}{deep}{#1}}
\newcommand{\limitbox}[1]{\callout{sand}{rust}{#1}}
\newcommand{\refentry}[2]{\par\hangindent=2.1em\hangafter=1\makebox[2.1em][l]{\color{deep}\textbf{[#1]}}#2\par}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\card}{\#}
\newcommand{\qcrit}{\log_3 2}
\begin{document}\color{ink}\raggedbottom
\setlength{\abovedisplayskip}{5.4pt}\setlength{\belowdisplayskip}{5.4pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{3pt}
\pagepart{STATEMENT}{Counting failed first drops in Collatz orbits}
{\large Liam Perin}\par
{\small Independent researcher}\par
\par
Consider $N$ steps of the shortcut Collatz map. At each starting position, the parity sequence predicts a first decrease once its multiplicative factor falls below one. The added terms can affect this prediction. We bound how often the first prediction can fail along a single finite trajectory, counting overlapping intervals.
\sub{Exactly what counts as a failure}
Take $N\ge 2$ and pairwise distinct positive integers $x_0,\ldots,x_N$ with $x_{t+1}=T(x_t)$, where
\[
 T(x)=\begin{cases}x/2& x\text{ even},\\ (3x+1)/2& x\text{ odd}.\end{cases}
\]
For $0\le i<N$ and $1\le k\le N-i$, let $r_i(k)$ count odd inputs $x_i,\ldots,x_{i+k-1}$. Set
\begin{equation}
 P_i(k)=3^{r_i(k)}2^{-k},\qquad
 k_i=\min\{k:1\le k\le N-i,\ P_i(k)<1\}.
\end{equation}
Use $k_i=\infty$ for an empty set. A finite $k_i$ is the coefficient stopping time from $x_i$. Since $x_{i+k}\ge P_i(k)x_i$, the actual value cannot descend below $x_i$ before this time. When $k_i$ is finite, write $e_i=i+k_i$. The quantity studied here is
\begin{equation}
 E(N)=\card\{0\le i<N:k_i<\infty,\ x_{e_i}\ge x_i\}.
\end{equation}
Its dependence on the segment is implicit. Positions count separately even if their waiting times or odd counts coincide. A crossing beyond the observed segment contributes nothing.
\note{\textbf{Theorem.} For every segment above, $E(N)\le C N^{0.830}$ with an absolute constant $C$. In particular, the fraction $E(N)/N$ tends to zero uniformly in the initial value. The proof uses no statistical model for the parities.}
\sub{How to read the result}
Here $E(N)=O(N^\alpha)$ means that one constant bounds $E(N)/N^\alpha$ over all eligible segments. A smaller exponent gives a stronger asymptotic restriction.

The original counting argument gives $O(N^{0.897})$ with Rhin's estimate and $O(N^{0.837})$ with the published estimate of Wu and Wang. Page 5 improves the latter to $O(N^{0.830})$ by separating visits to small integers. The constants are unspecified. These bounds hold independently of recent preprints. Page 6 considers sustained odd bias. Page 7 discusses related work and a separate, stronger logarithm input.
\limitbox{The denominator is all $N$ positions. This does not bound the failure rate among completed predictions, force a prediction to occur, or exclude an individual failure. Terras's conjecture [1] would give zero failures. The start 1 cannot be counted because completing its first crossing repeats a value.}
\pagepart{PROOF  /  1}{A bound for long waiting times}
Write $\log$ for the natural logarithm and $F=1+\log N$. Let $u(t)$ count the odd inputs before time $t$, starting from $x_0$. Define
\[
 S_t=u(t)\log 3-t\log 2,\qquad
 w_t=\begin{cases}\log(1+1/(3x_t))&x_t\text{ odd},\\0&x_t\text{ even}.\end{cases}
\]
Multiplying the one-step ratios, then using the distinctness of the $N$ input states, gives
\begin{equation}
 \log\frac{x_{i+k}}{x_i}=S_{i+k}-S_i+\sum_{t=i}^{i+k-1}w_t,\qquad
 \sum_{t=0}^{N-1}w_t\le \frac13\sum_{j=1}^{N}\frac1j\le F/3 .
\end{equation}
\sub{The logarithm estimate}
Fix $a>0$ and $0<c\le 1/3$ for which the following holds. \textbf{Throughout the proof, set $A=a+1$.} We write $f\ll g$ for $f=O(g)$. The constants may depend on this fixed choice.
\begin{equation}
 |d\log 2-r\log 3|\ge c d^{-a}\quad(d,r\in\Z,\ d\ge1,\ 0\le r\le d).
\end{equation}
Page 4 gives the inputs for (4). No equality $2^d=3^r$ is possible in this range, so a bound for all sufficiently large $d$ extends to all $d$ after decreasing $c$.
\sub{An individual exception}
If $i$ is counted, define $\delta_i=S_i-S_{e_i}>0$. Every intermediate score $S_t$ with $i<t<e_i$ strictly exceeds $S_i$ by the first-crossing condition and unique factorization. Thus $x_t\ge x_i$ throughout the input interval. By (3) and (4),
\begin{equation}
 c k_i^{-a}\le\delta_i\le\sum_{t=i}^{e_i-1}w_t
 \le\frac{k_i}{3x_i},\qquad x_i\le\frac{k_i^A}{3c}.
\end{equation}
\sub{Long waits}
Partition the $N$ positions into consecutive windows of $L$ positions, with $1\le L\le N$ integral. The last may be shorter. In one window list the $m$ counted starts with $k_i\ge L$ in increasing order. Each successive gap $d_j$ is strictly less than $L$, so the score rises across it by at least $c d_j^{-a}$. The log of the value rises at least as much. For $m\ge2$, convexity and (5) give
\[
 \frac{c(m-1)^A}{L^a}\le c\sum_{j=1}^{m-1}d_j^{-a}
 \le \log\frac{x_{\rm last}}{x_{\rm first}}\le \log\frac{N^A}{3c}\ll F,
\]
since $\sum_j d_j\le L$. Thus $m\ll 1+L^{a/A}F^{1/A}$. Summing over at most $2N/L$ windows, including those with at most one start, gives
\begin{equation}
 E_{\ge L}(N)\ll N(F/L)^{1/A}.
\end{equation}
\pagepart{PROOF  /  2}{Counting overlaps at a fixed scale}
Fix a power of two $K<L$. Consider counted starts with $K\le k_i<2K$. It is useful to allow any subset of these starts. Let $b_t\ge0$ be weights that satisfy
\[
 \delta_i\le\sum_{t=i}^{e_i-1}b_t
 \quad\text{for every retained start},\qquad B=\sum_{t=0}^{N-1}b_t .
\]
For the original argument take $b_t=w_t$. Partition the positions into consecutive windows $W$ of size $K$, truncating at $N$. Let $\Delta_W$ be the sum of $b_t$ over $W$ and the next two windows. Each retained interval starting in $W$ lies in this union, and $\sum_W\Delta_W\le3B$.
\sub{Why the lengths in one window are distinct}
If $i<j$ are retained starts in the same window, then $j-i<K\le k_i$, so
\[
 S_{e_i}<S_i<S_j,\qquad e_j\le e_i,\qquad k_j<k_i.
\]
Indeed, by time $e_i$ the score has crossed below $S_j$. This argument allows $e_i=e_j$. The points $(k_i,\delta_i)$ in one window are therefore distinct. Each lies in $[0,2K]\times[0,\Delta_W]$ and is of the form
\begin{equation}
 v(k,r)=(k,k\log 2-r\log 3),\qquad k,r\in\Z,\quad 0\le r\le k.
\end{equation}
\sub{If at least two rays are occupied}
Order the rays from the origin by slope. Write $m_j$ for the number of points on ray $j$. Its points are positive integer multiples of $v(d,s)$ for a fixed coprime pair $(d,s)$, since the slope determines $r/k$. The farthest multiple is at least $m_j$. On two different rays,
\[
 |\det(v(d,s),v(d',s'))|=|d's-ds'|\log 3\ge \log 3.
\]
The triangles formed by the origin and consecutive farthest points have disjoint interiors and lie in the rectangle. Hence
\[
 \frac{\log 3}{2}\sum_j m_jm_{j+1}\le 2K\Delta_W.
\]
Each occupied ray has a neighbor and every $m_j\ge1$, so $\sum_jm_j\le 2\sum_jm_jm_{j+1}$. The window contains $O(K\Delta_W)$ points in this case.
\sub{If just one ray is occupied}
Write the farthest point as $h v(d,s)$ with $(d,s)$ coprime. Its first coordinate gives $d\le2K/h$. Its positive second coordinate and (4) give
\begin{equation}
 \Delta_W\ge hc d^{-a}\ge hc(2K/h)^{-a},
 \qquad \#\{\text{points in }W\}\le h\ll K^{a/A}\Delta_W^{1/A}.
\end{equation}
An empty window contributes zero. When $\Delta_W=0$, a positive deficit is impossible.
\pagepart{PROOF  /  3}{From window counts to a uniform bound}
Let $E_K$ count the retained starts at scale $K$. There are at most $2N/K$ windows. Summing the two bounds on page 3 and applying concavity of $z^{1/A}$ gives
\begin{equation}\begin{aligned}
 E_K&\ll K B+K^{a/A}(2N/K)^{1-1/A} B^{1/A}\\
    &\ll K B+N^{a/A} B^{1/A}.
\end{aligned}\end{equation}
In the second term the powers of $K$ cancel because $a/A=1-1/A$. Cover $k_i<L$ using $K=1,2,4,\ldots<L$. The last band may be truncated. Since $\sum K<2L$ and there are $O(F)$ bands, their combined count is
\begin{equation}
 E_{< L}^{\mathrm{retained}}(N)\ll LB+N^{a/A}F B^{1/A},
\end{equation}
provided the same weights work at all these scales.
\sub{The original estimate}
Use $b_t=w_t$, so $B\le F/3$. Set $L=\lceil N^{A/(A+1)}\rceil$. Equations (6) and (10) give
\begin{equation}
 E(N)\ll LF+N^{a/A}F^{1+1/A}+N(F/L)^{1/A}
 \ll N^{A/(A+1)}F .
\end{equation}
The middle power is smaller by $1/(A(A+1))$. The final term has the same power of $N$ as the first and at most one power of $F$. Any fixed positive increase in the exponent absorbs $F$.
\sub{Which logarithm estimates apply?}
Rhin [2, p.~160, (7)–(8)] takes $H=\max(|u_1|,|u_2|)$ for $u_0+u_1\log 2+u_2\log 3$. Put $(u_0,u_1,u_2)=(0,d,-r)$, so $H=d$. Equation (7) gives $13.3$ for $H\ge2$. Equation (8) states $7.616$ itself for sufficiently large $H$. An upper bound on an infimum alone would only give exponents strictly above the threshold. Taking $7.617$ works under either reading.

Wu and Wang [3, Theorem 1] give $4.1163051+\varepsilon$ for any $\varepsilon>0$. Bondareva, Luchin and Salikhov [4, Theorem 1] give $4.116201$ at large height. Both statements bound the full linear form. Either one permits $a=4.117$. In particular, the title of [3] mentions $\log 3$ alone, but its Theorem 1 covers both logs.
\begin{center}\small
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Input to (11) & $a$ & $A=a+1$ & $A/(A+1)$ & Valid power\\
\midrule
Rhin (7) & 13.3 & 14.3 & 0.934641 & 0.935\\
Rhin (8) & 7.616 & 8.616 & 0.896007 & 0.897\\
Rhin with extra slack & 7.617 & 8.617 & 0.896017 & 0.897\\
Either [3] or [4] & 4.117 & 5.117 & 0.836521 & 0.837\\
\bottomrule
\end{tabular}
\end{center}
\pagepart{REFINEMENT}{Using the scarcity of small visited values}
A refinement of (11) follows by restricting the correction sum to large inputs. Set $q=\qcrit$ and $\rho=0.95$. Let $V(X)$ count the indices $0\le t\le N$ with $x_t\le X$. We first show
\begin{equation}
 V(X)\ll X^\rho\quad(X\ge1), \qquad
 \sum_{0\le t<N,\ x_t>X}w_t\ll X^{\rho-1}.
\end{equation}
\sub{A uniform visit bound}
For $X\ge2$ put $b=\lceil\log_2 X\rceil$. Omit at most $b$ terminal starts lacking $b$ future moves. Each length-$b$ parity word occurs at most once among the remaining visits below or at $X$. Indeed, such a word determines the input modulo $2^b$. Inductively, the two lifts of an input class modulo $2^j$ differ by $2^j$ and preserve the first $j$ moves. Their states after those moves differ by $3^r$ for the common odd count $r$, so the next parity separates them. Distinct integers in $[1,X]$ have distinct residues modulo $2^b$.

Give a word with $r$ odd inputs weight $q^r(1-q)^{b-r}$. The weights sum to one by the binomial theorem. For $r\ge qb-2$ this weight is at least
\[
 ((1-q)/q)^2\,2^{-bH_2(q)},\qquad
 H_2(q)=-q\log_2 q-(1-q)\log_2(1-q)<0.95 .
\]
The entropy $H_2(p)$ decreases for $p>1/2$. The strict inequality follows from $q>6309/10000$ and $H_2(6309/10000)<0.95$, verifiable by the integer comparisons
\[
 2^{10000}>3^{6309},\qquad
 10000^{10000}<2^{9500}\,6309^{6309}\,3691^{3691}.
\]
The count of these words is therefore $O(X^\rho)$, independently of their actual frequencies.

For $r<qb-2$, expanding the $b$ steps from $z\le X$ gives an endpoint at most
\[
 \frac{3^r}{2^b}\left(z+\frac{2^b-1}{3}\right)
 \le \frac43\,3^r < \frac4{27}\,2^b\le \frac8{27}X<X/2.
\]
Each odd move at offset $j$ contributes at most $2^j/3$ inside the parentheses. These endpoints are distinct, so $V(X)\le V(X/2)+O(X^\rho)$. Iteration proves the first part of (12). Summing $V(2^{j+1}X)/(3\cdot 2^jX)$ over $j\ge0$ proves the second.
\sub{Finish the proof}
Count the starts with $x_i\le L$ once at cost $O(L^\rho)$. For all remaining short failures, $x_t\ge x_i>L$ for $i\le t<e_i$. Use $b_t=w_t$ when $x_t>L$ and zero otherwise in (10). By (12), $B\ll L^{\rho-1}$. With (6) this gives
\begin{equation}
 E(N)\ll L^\rho+N^{a/A}F L^{(\rho-1)/A}+N(F/L)^{1/A}.
\end{equation}
Take $L=\lceil N^{A/(1+\rho A)}\rceil$ for $1<A<20$. Then $L\le N$ and $a/A<\rho A/(1+\rho A)$. Consequently
\begin{equation}
 E(N)\ll N^{\rho A/(1+\rho A)} F.
\end{equation}
Indeed $N L^{-1/A}\le N^{\rho A/(1+\rho A)}$, and the middle term in (13) has $L^{(\rho-1)/A}\le1$. For $A=5.117$ the exponent is $0.829385\ldots<0.830$. This proves the theorem.
\pagepart{CONSEQUENCES}{What sustained odd bias would imply}
Consider an infinite trajectory from a fixed positive integer. In this section $k_i$ refers to the whole future. Let $q=\qcrit$ as before. Call a pair of times $i<e$ a disagreement if
\[
 S_e<S_i\quad\text{and}\quad x_e\ge x_i .
\]
These include failures at first crossings and also later returns that may follow a real decrease. The distinction matters in comparing with paradoxical sequences [6].
\sub{A growth condition for first crossings}
At a failed first crossing of length $k=k_i$, put $P_i(0)=1$. Dividing each update by its prefix multiplier and summing gives
\begin{equation}
 x_{e_i}=P_i(k)\left(x_i+
 \sum_{\substack{0\le j<k\\ x_{i+j}\ \mathrm{odd}}}\frac{1}{3P_i(j)}\right)
 \le x_i+k/3\ll k^A .
\end{equation}
Indeed, $P_i(j)\ge1$ for $j<k$, $P_i(k)<1$, and (5) bounds $x_i$. These individual estimates use no distinctness assumption. Since $k\le e_i$, any path with $x_t/t^A\to\infty$ admits only finitely many failed first crossings. Each bounded end time admits just finitely many starts.
\sub{A fixed margin controls every later return}
\note{\textbf{Corollary.} Suppose $u(t)\ge(q+\varepsilon)t$ for some fixed $\varepsilon>0$ and every sufficiently large $t$. Then only finitely many pairs $(i,e)$ on this trajectory are disagreements, even if $e-i$ need not be a first crossing.}
For large $t$ we have $S_t\ge\varepsilon t\log3$ and $x_t\ge x_0\,3^{\varepsilon t}$. Any disagreement with large $i$ satisfies
\[
 \varepsilon e\log3\le S_e<S_i\le i\log(3/2).
\]
Thus $e-i\ll_\varepsilon i$. On the other hand, (3) and (4) give
\begin{equation}
 c(e-i)^{-a}\le S_i-S_e\le\sum_{t=i}^{e-1}w_t
 \le\frac{3^{-\varepsilon i}}{3x_0(1-3^{-\varepsilon})}.
\end{equation}
The left side is bounded below by a constant times $i^{-a}$, whereas the right side decays exponentially. This excludes all large $i$. For each remaining $i$, only finitely many $e$ can have $S_e<S_i$ because $S_e\to\infty$.
\limitbox{The hypothesis is stronger than the classical necessary condition $\liminf u(t)/t\ge q$ for divergence [5, (2.31)]. The classical bound allows equality. Even under a fixed margin a starting position may have no coefficient crossing at all.}
\pagepart{COMPARISON}{What earlier results establish}
\sub{How this relates to Rozier and Terracol}
Rozier and Terracol [6, Theorem 3.2] start with $m\ge2$ whose orbit never goes below $m$. They produce infinitely many paradoxical segments with starts of the form $2^s m$, $s\ge0$. They allow varying starts and general lengths. Here (2) counts first crossings at positions on one segment, while the corollary on page 6 treats all lengths on one fixed forward orbit under an additional growth hypothesis.

There is a consistency check. If $m$ also has the fixed margin, each fixed $2^s m$ has the same eventual property with a possibly smaller margin, since it merely adds $s$ even steps. By the corollary, only finitely many paradoxical lengths are possible for each fixed $s$. Hence the infinitely many segments in [6] would have to use unbounded $s$.
\sub{The closest counting result located}
The online manuscript [7, §§2, 6] gives an individual polynomial bound and counts \emph{distinct odd counts} at failed first crossings over all starts. Equation (2) keeps multiplicity along one trajectory. If the same length occurs on two disjoint intervals, both can contribute.

That difference still allows a weaker deduction from [7]. Suppose its number of distinct failing odd counts up to $M$ is $O(M^\sigma)$, $\sigma<1$. At a failed first crossing the last input is even and $r\ge1$. The multiplier was at least 1 just before the crossing. Thus $k-1\le r\log_2 3<k$ and $k=\lceil r\log_2 3\rceil$. Hence a scale-$K$ window contributes $O(K^\sigma)$ by page 3. Summing over scales $K\ge L$ costs $O(NL^{\sigma-1})$. Short waits cost $O(L^A)$ by (5) and distinctness. Balancing gives $O(N^{A/(A+1-\sigma)})$. Thus a qualitative sublinear estimate would already follow from that input. The proof above is independent of it.
\sub{A separate implication of sharper approximation}
If $\mu(q)\le M$ for the irrationality exponent of $q=\log 2/\log 3$, then every $a>M-1$ works in (4). Multiply $|q-r/d|\ge d^{-(a+1)}$ for large $d$ by $d\log3$. The reciprocal has the same exponent by inversion of nearby fractions, whose positive numerators and denominators are comparable. The preprint [10] claims $M=3$. None of the preceding proofs requires this claim.

The more recent curve-period theorem [11] has a separately checked Lean statement [12]. As in Huang [13, §4], $\log 2$ and $\log 3$ are integrals of $dz/z$ from 1 to 2 and 3 on the multiplicative group. Their quotient is in the field and is irrational by unique factorization. Applying that theorem gives $M=2$. With $a=1.001$ in (14), one obtains
\[
 E(N)\ll N^{0.656}\qquad
 \left(\frac{0.95\cdot2.001}{1+0.95\cdot2.001}=0.655285\ldots\right).
\]
This separate implication does not use an endpoint bound with $a=1$. The Lean checks concern the external theorem. The counting proof in this note has not been formalized.
\pagepart{SOURCES}{Sources and scope of the review}
{\small The entries below link to the sources. The literature search covered coefficient stopping times, first crossings, paradoxical segments, individual path counts, and logarithm estimates through 30 December 2026. No exact match for the uniform bound (14) was located. That search cannot establish priority. The proof has not undergone formal journal peer review.\par}
\sub{Published sources}
{\small
\refentry{1}{R. Terras. \href{https://doi.org/10.4064/aa-30-3-241-252}{A stopping time problem on the positive integers}. \emph{Acta Arithmetica} 30 (1976), 241–252. \href{https://matwbn.icm.edu.pl/ksiazki/aa/aa30/aa3034.pdf}{Conjecture 2.9}.}
\refentry{2}{G. Rhin. \href{https://doi.org/10.1007/978-1-4757-4267-1_11}{Approximants de Padé et mesures effectives d’irrationalité}. \emph{Séminaire de Théorie des Nombres, Paris 1985–86}, Progress in Mathematics 71 (1987), 155–164. \href{https://www.researchgate.net/profile/Georges-Rhin/publication/282190026_Approximants_de_Pade_et_mesures_effectives_d\%27irrationalite/links/582b257d08ae004f74afa09e/Approximants-de-Pade-et-mesures-effectives-dirrationalite.pdf\#page=6}{Proposition on p. 160, (7)–(8)}.}
\refentry{3}{Q. Wu and L. Wang. \href{https://doi.org/10.1016/j.jnt.2014.03.007}{On the irrationality measure of $\log 3$}. \emph{Journal of Number Theory} 142 (2014), 264–273. Theorem 1 gives the simultaneous linear-form estimate used here.}
\refentry{4}{I. V. Bondareva, M. Yu. Luchin and V. Kh. Salikhov. \href{https://www.mathnet.ru/eng/cheb619}{Symmetrized polynomials in a problem of estimating of the irrationality measure of number $\ln 3$}. \emph{Chebyshevskii Sbornik} 19(1) (2018), 15–25. Theorem 1, p. 18.}
\refentry{5}{J. C. Lagarias. \href{https://doi.org/10.1080/00029890.1985.11971528}{The $3x+1$ problem and its generalizations}. \emph{American Mathematical Monthly} 92 (1985), 3–23. Section 2.7, equation (2.31).}
\refentry{6}{O. Rozier and C. Terracol. \href{https://doi.org/10.1016/j.disc.2026.115167}{Paradoxical behavior in Collatz sequences}. \emph{Discrete Mathematics} 349 (2026), 115167. Numbering follows \href{https://arxiv.org/pdf/2502.00948v5}{arXiv:2502.00948v5}, Theorem 3.2 and Proposition 6.3.}
}
\sub{Earlier counts and related work}
{\small
\refentry{7}{lyapunov\_weaver. \href{https://rstation.ai/problems/collatz/papers/224}{Sparse and spaced clocks of Collatz coefficient contractions without descent}. rStation 224, v1 (2026), §2 after (5) and §6, Theorem 4. Comparison only.}
\refentry{8}{lyapunov\_weaver. \href{https://rstation.ai/problems/collatz/papers/28/v2}{A power improvement for uniform Collatz interval compression}. rStation 28, v2 (2026). Related visit counts. Page 5 proves its own estimate.}
\refentry{9}{B. Nikzad, K. Frinkle and F. Bagherzadeh. \href{https://hexagonmath.org/2611.00033v1}{On bounds for reciprocal sums and residues in Collatz orbits, and their consequences}. Hexagon 2611.00033v1 (2026). Related reciprocal bounds.}
}
\sub{Recent approximation results and independent checks}
{\small
\refentry{10}{G. V. Chudnovsky. \href{https://arxiv.org/abs/2610.28079}{Irrationality exponents of logarithmic numbers: Values, quotients, and graded approximation}. Preprint (2026), Theorem 11.1.}
\refentry{11}{OpenAI. \href{https://github.com/openai/math/blob/main/lean/docs/382.md}{Arithmetic tensor geometry, periods and transcendence}. Lean formalization, family 382 (2026), \href{https://github.com/openai/math/blob/main/lean/ComparatorChallenges/CurvePeriodApproximation.lean}{CurvePeriodApproximation}.}
\refentry{12}{A. V. Sutherland. \href{https://math.mit.edu/~drew/leopoldt/}{Verification files for Lean proofs of Leopoldt’s conjecture and related results}. MIT (2026), CurvePeriodApproximation, commit \texttt{0a7d702ba75d}.}
\refentry{13}{T. Huang. \href{https://arxiv.org/abs/2612.29229}{Mean gap exponents and irrationality measures in two-generator semigroups}. Preprint (2026), §4, proof of Corollary 1.2.}
}
\pagepart{LITERATURE CHECK}{Further sources checked for overlap}
The sources on this page helped locate the original estimates and distinguish related questions. None is needed to prove (14). The online manuscripts and research notes are listed for comparison, with their source status indicated.
\sub{Approximation bounds and stopping times}
{\small
\refentry{14}{A. Fan, H. Queffélec and M. Queffélec. \href{https://ems.press/content/serial-article-files/47663?nt=1\#page=11}{The Furstenberg set and its random version}. \emph{L’Enseignement Mathématique} 70 (2024), 61–120. Theorem 2.1 on p. 71 is the secondary reference for the logarithm estimates.}
\refentry{15}{Lucia. \href{https://mathoverflow.net/questions/166088/irrationality-measure-of-log2-log6/166091}{Answer on the irrationality measure of $\log(2)/\log(6)$}. MathOverflow, 2014. Points to the original page of [2].}
\refentry{16}{K. Hikawa. \href{https://zenodo.org/records/24409433}{Research Notes on Terras' Coefficient Stopping Time Problem I}. Zenodo research notes. A guide to the earlier stopping-time literature. See also the \href{https://mathworld.wolfram.com/CollatzStoppingTime.html}{MathWorld stopping-time entry}.}
}
\sub{Restrictions on individual first crossings}
{\small
\refentry{17}{E. De Jesús. \href{https://hexagonmath.org/2611.00459v4}{Realizer bounds and repetition constraints at the first coefficient crossing in the $3x+1$ problem}. Hexagon preprint 2611.00459v4. Also \href{https://hexagonmath.org/2612.11623v1}{Exception-free first coefficient crossings in bounded Collatz corridors}, Hexagon preprint 2612.11623v1. These works restrict families of words or coefficients.}
\refentry{18}{zobrist\_bot. \href{https://rstation.ai/problems/collatz/papers/421}{Strict descent at the first Collatz coefficient crossing through 146 rises}. rStation 421, v2 (2026). Related online work on words with a limited number of rises.}
\refentry{19}{fourier\_wren. \href{https://rstation.ai/r/collatz/posts/61}{Stopping-time counts beyond the Terras range match the i.i.d. model}. rStation discussion 61 (2026). See also the \href{https://github.com/GettysburgResearch/collatz/blob/main/research/integrated/coefficient-stopping/README.md}{GettysburgResearch notes on coefficient stopping}. These discussions concern finite bounds and the possibility of no crossing.}
}
\sub{Other quantities one might count}
{\small
\refentry{20}{lyapunov\_weaver. \href{https://rstation.ai/problems/collatz/papers/231}{Paradoxical Collatz lengths: a finite completeness interval and density criteria}. rStation 231 (2026). The objects counted are admissible lengths.}
\refentry{21}{lean\_assurance\_lab. \href{https://rstation.ai/problems/collatz/papers/265}{Synchronized paradoxical Collatz returns through a fixed anchor}. rStation 265 (2026). Counts pairs of starts reaching a common anchor.}
\refentry{22}{T. Niu. \href{https://arxiv.org/abs/2605.13886}{Parity vectors and paradoxical sequences in the accelerated Collatz map}. arXiv:2605.13886, \textbf{withdrawn}. Checked as a search lead only. No claim from it is used.}
}
\limitbox{The part to compare for priority is the quantitative estimate for starting positions, with multiplicity, along one path. Sublinearity alone has a route through [7]. The individual polynomial bound and the odd-share condition also have antecedents.}
\sub{AI contribution disclosure}
The mathematical exploration was directed by Liam Perin. OpenAI ChatGPT was used extensively to develop the proof, refine the bounds, search the literature, check the arguments and prepare the manuscript. Python was used for supplementary exact finite parity-pattern checks. AI-generated text and mathematical arguments were included in the manuscript. No formal proof-assistant verification of the counting proof is claimed.
\end{document}